\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{mathtools,amssymb,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\M}{\mathcal M}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\PSp}{\operatorname{PSp}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\nd}{\mathrm{nd}}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\numberwithin{equation}{section}
\title{Rationality of the moduli space of curves of genus nine}
\author{Vlado Vojdanovski}
\date{}
\hypersetup{
  pdftitle={Rationality of the moduli space of curves of genus nine},
  pdfauthor={Vlado Vojdanovski}
}

\begin{document}
\begin{abstract}
We prove that the coarse moduli space of smooth complex curves of
genus nine is rational. Starting with Mukai's realization by linear
sections of the Lagrangian Grassmannian, we use the radical of an
alternating form to reduce the quotient to four-dimensional subspaces
of $\Sym^2\C^3\oplus\Sym^2(\C^3)^*$. The two projections of such a
subspace give a family of isomorphisms between rank-four bundles.
A determinant twist and a Cayley transformation identify the moduli
field with a purely transcendental extension of degree sixteen of
an eight-dimensional finite-group invariant field. A permutation
representation of $S_4\wr C_2$ makes this latter field rational after
adjoining eight variables, completing the proof.
\end{abstract}
\maketitle

\section{Introduction}

Let $\M_9$ denote the coarse moduli space of smooth, connected,
unpointed complex curves of genus nine. Mukai realizes a general such
curve as a linear section of the Lagrangian Grassmannian
$LG(3,6)\subset\PP^{13}$, and identifies isomorphisms of the curves
with the corresponding projective symplectic transformations
\cite[Theorems A--C]{Mukai}. Canning and Larson give the associated
quotient-stack description on the nonpentagonal locus
\cite[Section 6, especially Corollary 6.5]{CanningLarson}.
We use this presentation to compute the birational type of $\M_9$.

\begin{theorem}\label{thm:main}
The variety $\M_9$ is rational over $\C$. Equivalently,
\[
\C(\M_9)\simeq\C(t_1,\ldots,t_{24}).
\]
\end{theorem}

The proof has three stages. First, the primitive third exterior power
of a six-dimensional symplectic space carries an alternating form.
Its restriction to a general nine-plane has a radical line. The
stabilizer of a general line is $\SL_3\rtimes C_2$, and the radical
construction gives
\begin{equation}\label{eq:intro-reduction}
\C(\M_9)\simeq
\C\bigl(\Gr(4,\Sym^2\C^3\oplus\Sym^2(\C^3)^*)\bigr)
^{\SL_3\rtimes C_2}.
\end{equation}
The involution exchanges the two symmetric-square summands.

Second, a general four-plane is the graph of an isomorphism between
its two projections. A determinant twist removes the action of the
center of $\SL_3$ on this isomorphism. The remaining exchange acts
by matrix inversion, which a Cayley transformation linearizes. This
produces sixteen independent variables over a base field $K$.

Finally, a general pencil of plane conics has four base points in
projective general position. The resulting projective-frame
description identifies $K$ with an invariant field for
$W=S_4\wr C_2$ acting on $\PP(\Mat_3)$. Comparing this representation
with the eight-dimensional permutation representation of $W$ proves
that $K$ becomes rational after adjoining eight variables. The
sixteen variables already obtained from the graph construction then
give Theorem~\ref{thm:main}.

All varieties, vector spaces, and algebraic groups below are over
$\C$. We write $\Gr(k,E)$ for the Grassmannian of $k$-dimensional
subspaces of $E$, and $\PP(E)$ for its space of lines. For an
irreducible variety $X$ with a group action, $\C(X)^G$ denotes the
field of invariant rational functions. We may replace a variety by
a nonempty invariant open subset when computing this field. Duals
are denoted by a superscript $\vee$ or $*$.

\section{The radical of the Mukai linear section}\label{sec:radical}

\subsection{The primitive representation}
Let $(V,\omega)$ be a six-dimensional symplectic vector space and put
\[
R=\ker\left(c\colon\bigwedge^3V\longrightarrow V\right),
\]
where
\[
c(u\wedge v\wedge w)=
\omega(u,v)w-\omega(u,w)v+\omega(v,w)u.
\]
The primitive space $R$ has dimension fourteen. Mukai's theorem,
in the subspace convention used in \cite[Section 6]{CanningLarson},
gives
\begin{equation}\label{eq:mukai}
\C(\M_9)\simeq\C(\Gr(9,R))^{G},\qquad G=\PSp(V).
\end{equation}
Indeed, the nonpentagonal locus is the quotient of the open set of
transverse linear sections by the projective symplectic group.
Over $\C$, the projective symplectic similitude group appearing in
that description equals $\PSp(V)$.

Choose complementary Lagrangian subspaces $A$ and $A^*$ in $V$, with
dual bases $e_1,e_2,e_3$ and $f_1,f_2,f_3$, so that
$\omega(e_i,f_j)=\delta_{ij}$. Set
\[
a=e_1\wedge e_2\wedge e_3,\qquad
b=f_1\wedge f_2\wedge f_3,\qquad
\mathrm{vol}=a\wedge b.
\]
Define the wedge pairing $\Omega$ on $\bigwedge^3 V$ by
\[
r\wedge r'=\Omega(r,r')\,\mathrm{vol}.
\]
It is alternating and $\Sp(V)$-invariant. We use the same symbol
for its restriction to $R$.

Here is a concrete description of its nondegeneracy. Let
$\epsilon_i$ and $\phi_j$ be the covectors dual to $e_i$ and $f_j$
on the two summands. The mixed exterior powers have bases
\[
q_{ij}=e_i\wedge\iota_{\phi_j}b,\qquad
p_{ij}=f_i\wedge\iota_{\epsilon_j}a.
\]
Contraction $c$ is alternating in the two indices on each of these
bases, and is an isomorphism from the skew coefficient matrices to
the corresponding three-dimensional summand of $V$. Its kernel
therefore consists of symmetric coefficient matrices. It follows that,
as an $\SL(A)$-module,
\begin{equation}\label{eq:R-decomp}
R=\C a\oplus Q\oplus Q^*\oplus\C b,
\qquad Q=\Sym^2 A.
\end{equation}
If $X,Y$ are the symmetric matrices in the two mixed summands, then
\[
\Omega(a,b)=1,\qquad
\Omega(q_{ij},p_{kl})=\delta_{il}\delta_{jk},\qquad
\Omega(X,Y)=\tr(XY).
\]
Each summand in \eqref{eq:R-decomp} is isotropic, and
$\C a\oplus\C b$ is orthogonal to $Q\oplus Q^*$.
Thus $\Omega$ is nondegenerate. In these coordinates $g\in\SL(A)$
acts on the mixed summands by
\begin{equation}\label{eq:SL-action}
(X,Y)\longmapsto(gXg^t,g^{-t}Yg^{-1}).
\end{equation}

\subsection{The radical map}
On a nonempty open subset of $\Gr(9,R)$, the restriction of $\Omega$
has rank eight. Its radical defines an equivariant morphism
\[
U\longmapsto\ell(U)=\rad(\Omega|_U)\in\PP(R).
\]
For a line $\ell\subset R$, the quotient
\[
E_\ell=\ell^\perp/\ell
\]
is symplectic of dimension twelve. Any symplectic eight-plane in
$E_\ell$ lifts to a nine-plane with radical exactly $\ell$. This
proves that the radical map is dominant, and describes every fiber.
Taking symplectic orthogonal complements identifies the fiber over
$\ell$ with the open set of nondegenerate four-planes
\begin{equation}\label{eq:radical-fiber}
\Gr(4,E_\ell)_{\nd}.
\end{equation}
Explicitly,
$U\mapsto(U/\ell)^\perp$, and the inverse sends $Z$ to the inverse
image of $Z^\perp$ in $\ell^\perp$.

\subsection{The stabilizer of a general line}
Put $\rho=a+b$ and $\ell_0=\C\rho$. From \eqref{eq:R-decomp},
\begin{equation}\label{eq:reduced-space}
\ell_0^\perp=\ell_0\oplus Q\oplus Q^*,\qquad
E_{\ell_0}\simeq Q\oplus Q^*.
\end{equation}
Its alternating form is
\begin{equation}\label{eq:mixed-form}
\Omega\bigl((X,Y),(X',Y')\bigr)=\tr(XY'-X'Y).
\end{equation}

\begin{lemma}\label{lem:stabilizer}
The orbit of $\ell_0$ in $\PP(R)$ is open. Its stabilizer in $G$ is
\[
H=\SL(A)\rtimes\langle\tau\rangle,
\qquad \tau^2=1,\qquad \tau g\tau=g^{-t}.
\]
On the Grassmannian of $E_{\ell_0}$, the action of $\SL(A)$ is
given by \eqref{eq:SL-action}, and $\tau$ exchanges the two
matrix coordinates.
\end{lemma}

\begin{proof}
For a three-vector $\rho$, define an endomorphism $K_\rho$ of $V^*$
by
\[
\iota_{K_\rho(\alpha)}\mathrm{vol}
=(\iota_\alpha\rho)\wedge\rho.
\]
For $\rho=a+b$, a direct contraction gives eigenvalue $1$ on the
dual of $A$ and eigenvalue $-1$ on the dual of the other Lagrangian
summand. For $h\in\Sp(V)$, equivariance takes the form
$K_{h\rho}=h^{-t}K_\rho h^t$, and replacing $\rho$ by $c\rho$
replaces $K_\rho$ by $c^2K_\rho$.
Consequently, an element stabilizing $\ell_0$ preserves or exchanges
the two Lagrangian summands.

A symplectic transformation preserving both summands has the form
$d(g)=\operatorname{diag}(g,g^{-t})$ for $g\in\GL(A)$. It sends
$\rho$ to $(\det g)a+(\det g)^{-1}b$, so it stabilizes $\ell_0$
exactly when $(\det g)^2=1$. Multiplication by $-I_V$ identifies
the determinant $-1$ component with the determinant $1$ component.
Their image in $G$ is therefore $\SL(A)$.

The transformation
\[
s(e_i)=\sqrt{-1}\,f_i,\qquad
s(f_i)=\sqrt{-1}\,e_i
\]
is symplectic, satisfies $s^2=-I_V$, and sends $\rho$ to
$-\sqrt{-1}\rho$. Every exchanging stabilizer is $s$ times a
preserving stabilizer. Its image $\tau$ in $G$ has order two and
conjugates $g$ to $g^{-t}$. This determines the whole stabilizer.
Since $\dim G-\dim H=21-8=13=\dim\PP(R)$, the orbit is open.

To describe the linear action underlying its Grassmannian action,
use
\begin{equation}\label{eq:line-twist}
E_{\ell_0}\otimes\ell_0^*.
\end{equation}
The central element $-I_V$ acts by $-1$ on each factor, so
\eqref{eq:line-twist} is an $H$-representation. Tensoring by this
fixed line preserves the Grassmannian. Trivialize the line using
$\rho$. The action of $\SL(A)$ remains \eqref{eq:SL-action}.
The line-dual factor multiplies the action of $s$ on $E_{\ell_0}$
by $\sqrt{-1}$, and the resulting action exchanges $q_{ij}$ with
$p_{ij}$. Hence $\tau(X,Y)=(Y,X)$. The swap reverses
\eqref{eq:mixed-form} and preserves its nondegenerate subspaces.
\end{proof}

\begin{proposition}\label{prop:radical-reduction}
With the action in Lemma~\ref{lem:stabilizer},
\[
\C(\M_9)\simeq\C(Y)^H,
\qquad Y=\Gr(4,Q\oplus Q^*)_{\nd}.
\]
\end{proposition}

\begin{proof}
Over the open orbit $G/H$, the radical map and
\eqref{eq:radical-fiber} give the associated bundle $G\times^H Y$.
One may verify this by pulling back along $G\to G/H$, where the
bundle becomes $G\times Y$. Restricting invariant rational
functions to the fiber over $\ell_0$ identifies its $G$-invariant
field with $\C(Y)^H$. The radical map is dominant, so the preimage
of this orbit is dense in $\Gr(9,R)$ and meets the open set of
smooth Mukai sections. Equation~\eqref{eq:mukai} gives the result.
\end{proof}

\section{Graphs and the determinant twist}\label{sec:graphs}

Set
\[
B=\Gr(4,Q)\times\Gr(4,Q^*),
\]
and let $\cS,\cT$ be the tautological rank-four bundles pulled back
from the two factors. A four-plane in $Q\oplus Q^*$ whose two
projections are injective is uniquely the graph of an isomorphism
$x\colon S\to T$. This gives a birational presentation over $B$
by the relative isomorphism scheme $\Isom_B(\cS,\cT)$.

This graph chart meets $Y$ over a dense open subset of $B$.
Indeed, on the open set where the pairing $S\times T\to\C$ is
perfect, identify $T$ with $S^*$. Choose $x$ so that
$\beta(u,v)=x(v)(u)$ is a nonsingular alternating form. The
restriction of \eqref{eq:mixed-form} to its graph is
$\beta(u,v)-\beta(v,u)=2\beta(u,v)$, which is nondegenerate.
Thus the nondegeneracy condition removes a proper closed subset
of the graph chart. Proposition~\ref{prop:radical-reduction} yields
\begin{equation}\label{eq:isom-H}
\C(\M_9)\simeq\C\bigl(\Isom_B(\cS,\cT)\bigr)^H.
\end{equation}
The involution acts by
\begin{equation}\label{eq:graph-inversion}
\tau(S,T,x)=(T,S,x^{-1}),
\end{equation}
where the coordinate identifications of Lemma~\ref{lem:stabilizer}
identify the exchanged factors.

The center $\mu_3$ of $\SL(A)$ fixes $B$. For $\zeta^3=1$, the
element $\zeta I_A$ acts on $\cS$ by $\zeta^2$ and on $\cT$ by
$\zeta^{-2}$. Define
\begin{equation}\label{eq:twisted-bundles}
\cE=\cS\otimes(\det\cS)^*,\qquad
\cF=\cT\otimes(\det\cT)^*.
\end{equation}
Their central characters are respectively $\zeta^{2-8}=1$ and
$\zeta^{-2+8}=1$. Hence they carry $\PGL(A)$-equivariant vector
bundle structures. The involution exchanges them, and its square
is the identity.

\begin{proposition}\label{prop:center-quotient}
Put $J=\PGL(A)\rtimes\langle\tau\rangle$. There is an identification
\begin{equation}\label{eq:isom-J}
\C(\M_9)\simeq\C\bigl(\Isom_B(\cE,\cF)\bigr)^J,
\end{equation}
under which the involution continues to act by inversion of the
isomorphism.
\end{proposition}

\begin{proof}
For an isomorphism $x\colon S\to T$, set $d=\det x$. The tensor
$x\otimes(d^{-1})^*$ is an isomorphism from
$S\otimes(\det S)^*$ to $T\otimes(\det T)^*$. These tensors define
a morphism of relative isomorphism schemes
\begin{equation}\label{eq:det-map}
x\longmapsto x\otimes(d^{-1})^*
\end{equation}
whose expression in local bases is
\[
X\longmapsto Z=\frac{X}{\det X}.
\]
The center acts on $X$ by $\zeta^{-4}=\zeta^2$, whose image is the
whole scalar group $\mu_3$.

The displayed matrix map is its quotient. To see this at the
coordinate-ring level, write $d=\det X$. Then
\[
X=dZ,\qquad d^3\det Z=1.
\]
Thus the coordinate ring of the source is
\[
\C[Z_{ij},(\det Z)^{-1},d]\big/(d^3\det Z-1).
\]
The scalar group fixes $Z$ and multiplies $d$ by a cube root of
unity. Its invariant subring is
$\C[Z_{ij},(\det Z)^{-1}]$. This calculation is compatible with
change of bases, so \eqref{eq:det-map} realizes the relative
$\mu_3$ quotient.

The construction is equivariant for $\SL(A)$ and commutes with
inversion, since
\[
\frac{X^{-1}}{\det(X^{-1})}
=\left(\frac{X}{\det X}\right)^{-1}.
\]
Taking the remaining invariants in \eqref{eq:isom-H} proves
\eqref{eq:isom-J}.
\end{proof}

\section{The base quotient and projective frames}\label{sec:base}

We now describe the field
\begin{equation}\label{eq:KL}
L=\C(B)^{\PGL(A)},\qquad K=\C(B)^J.
\end{equation}
The description also supplies the generic freeness needed to
descend the bundles \eqref{eq:twisted-bundles}.

\subsection{Pencils of conics}
The annihilator of a general four-plane $S\subset\Sym^2 A$ is
a pencil of conics in $\PP(A)$. Its base locus consists of four
distinct points with no three collinear. Conversely, these four
points determine their pencil of conics. The group $\PGL(A)$
acts transitively on unordered configurations of this kind.
An ordering gives a projective frame, whose stabilizer is trivial,
so the stabilizer of the unordered configuration is $S_4$.

For an explicit model, use the pencil
\[
\langle x^2-y^2,\ y^2-z^2\rangle.
\]
Its four base points are
\[
(1:1:1),\quad(1:-1:-1),\quad(-1:1:-1),\quad(-1:-1:1).
\]
Their projective stabilizer is represented by the determinant-one
signed permutation matrices
\[
\Gamma\subset\SO_3(\C),\qquad \Gamma\simeq S_4.
\]
Indeed, this group has order twenty-four and permutes the four
points faithfully, while every projective automorphism preserving
them is determined by its permutation. It contains no scalar
matrix other than the identity. With the pairing of symmetric
matrices given by trace, the annihilator of the displayed pencil is
\[
S_0=\langle x^2+y^2+z^2,\ xy,\ xz,\ yz\rangle.
\]
Use the corresponding four-plane $T_0$ in the dual symmetric
square. The coordinates identify their two stabilizers with the
same orthogonal group $\Gamma$.

\subsection{The finite group}
Write a point of the product of these two open orbits as
\[
S=\Sym^2(F)S_0,\qquad T=\Sym^2(H)T_0,
\qquad F,H\in\PGL_3.
\]
The frames $F,H$ are determined up to right multiplication by
$\Gamma$. The connected group acts by
\[
(F,H)\longmapsto(gF,g^{-t}H).
\]
Its orbits on the space of frames are exactly the fibers of
\begin{equation}\label{eq:relative-matrix}
(F,H)\longmapsto M=H^tF\in\PGL_3.
\end{equation}
For example, setting $g=F^{-1}$ represents the same orbit by
$(I,M^t)$. Right changes of frames give the left and right
$\Gamma$ actions on $M$, and exchange of the frames gives
$M\mapsto M^t$.

Let $V_0=\Mat_3(\C)$ and
\[
W=(\Gamma\times\Gamma)\rtimes C_2= S_4\wr C_2,
\]
where the involution exchanges the two factors. This group has a
linear representation on $V_0$ given by
\begin{equation}\label{eq:W-action}
(a,b)\cdot M=bMa^{-1},\qquad \tau\cdot M=M^t.
\end{equation}
Orthogonality of $a,b$ shows that transpose conjugates $(a,b)$ to
$(b,a)$, as required. Reindexing the right frame changes by their
inverses gives precisely this action. The invertible projective
matrices form a dense open of $\PP(V_0)$.

\begin{proposition}\label{prop:base}
The frame construction identifies
\begin{equation}\label{eq:base-fields}
L\simeq\C(\PP(V_0))^{\Gamma\times\Gamma},\qquad
K\simeq\C(\PP(V_0))^W.
\end{equation}
The action of $J$ on $B$ is generically free, and $L/K$ is a
quadratic extension.
\end{proposition}

\begin{proof}
The invariant \eqref{eq:relative-matrix} and the frame ambiguities
prove the field identifications. We check freeness explicitly.
If $(a,b)$ acts trivially on $\PP(V_0)$, its linear action on $V_0$
is a scalar, so
\[
bMa^{-1}=\lambda M\quad\text{for all }M\in V_0
\]
for some $\lambda\in\C^*$. Taking $M=I$ gives $b=\lambda a$.
It follows that $a$ commutes with every matrix and hence is scalar.
Since $\Gamma$ has no nonidentity scalars, $a=b=I$.

If an element of the other component acts trivially on $\PP(V_0)$,
the same argument would give
\[
aM^ta^{-1}=M\quad\text{for all }M\in V_0.
\]
This would make transpose an algebra automorphism. Transpose
reverses multiplication, and $\Mat_3$ is noncommutative, giving a
contradiction. Thus the projective action of $W$ is faithful.
The fixed locus of each nonidentity element is a proper closed
subset, and their finite union has a nonempty complement. Hence
$W$ acts freely on a dense open subset of $\PP(V_0)$.

For completeness, a stabilizer of $(S,T)$ under the connected
group, expressed using the frames $F,H$, gives a pair of frame
changes in $\Gamma\times\Gamma$ fixing $[M]$. A stabilizer in the
other component similarly gives an element of
$W\setminus(\Gamma\times\Gamma)$ fixing $[M]$. Over the free
locus just found, both are trivial. Thus $J$ acts generically
freely on $B$. Finally, the faithful finite action gives
\[
[L:K]=[W:\Gamma\times\Gamma]=2.
\]
\end{proof}

\section{Sixteen rational fiber coordinates}\label{sec:cayley}

\begin{proposition}\label{prop:fiber}
There are sixteen elements algebraically independent over $K$ such that
\begin{equation}\label{eq:sixteen}
\C(\M_9)\simeq K(z_1,\ldots,z_{16}).
\end{equation}
\end{proposition}

\begin{proof}
We first make the bundle descent explicit. Let $D\subset\PGL_3$
be the $W$-free open subset obtained in
Proposition~\ref{prop:base}, and put $\Gamma_0=\Gamma\times\Gamma$.
The frame description identifies the corresponding open subset of
$B$ with
\[
(\PGL_3\times D)/\Gamma_0,\qquad
(F,M)\cdot(a,b)=(Fa,b^{-1}Ma).
\]
Its map to $D/\Gamma_0$ becomes the trivial $\PGL_3$-bundle after
the finite étale base change $D\to D/\Gamma_0$. It is therefore
a principal $\PGL_3$-bundle. The equivariant bundles $\cE,\cF$
descend along this map and give, at the generic point of the
quotient, four-dimensional vector spaces $E,F$ over $L$.
In particular, the connected-group invariant field in
\eqref{eq:isom-J} is the function field of $\Isom_L(E,F)$.

Let $\sigma$ be the nontrivial automorphism of $L/K$. The exchange
involution supplies $\sigma$-semilinear isomorphisms
\[
u\colon E\longrightarrow F,\qquad
v\colon F\longrightarrow E,
\qquad vu=1_E,\quad uv=1_F.
\]
Choose an $L$-basis $e_1,\ldots,e_4$ of $E$ and the basis
$u(e_1),\ldots,u(e_4)$ of $F$. The two bases are exchanged by
the involution. Consequently, if $X=(X_{ij})$ is the generic
matrix of an isomorphism $E\to F$, the action on its function
field is
\begin{equation}\label{eq:sigma-X}
\sigma|_L\text{ is the nontrivial automorphism},\qquad
\sigma(X)=X^{-1}.
\end{equation}
This follows directly from \eqref{eq:graph-inversion} in the
paired bases.

On the dense open subset where $X+I$ is invertible, set
\begin{equation}\label{eq:cayley}
C=(X-I)(X+I)^{-1}.
\end{equation}
The inverse change of coordinates is
$X=(I-C)^{-1}(I+C)$. Since both factors are rational functions
of the same matrix, they commute. Substitution of $X^{-1}$ in
\eqref{eq:cayley} gives
\[
\sigma(C)=-C.
\]
Choose $b\in L\setminus K$ and put $\theta=b-\sigma(b)$. Then
$\theta\ne0$ and $\sigma(\theta)=-\theta$. All sixteen entries
of $C/\theta$ are therefore fixed. Denote them by
$z_1,\ldots,z_{16}$.

The Cayley change of coordinates is birational and multiplication
by $\theta$ is invertible over $L$, so
\[
L(X_{ij})=L(C_{ij})=L(z_1,\ldots,z_{16}),
\]
with the $z_i$ algebraically independent over $L$. In the last
field $\sigma$ acts only on $L$, and hence its fixed field is
$K(z_1,\ldots,z_{16})$. Equation~\eqref{eq:isom-J} proves the
proposition.
\end{proof}

\section{Stable rationality of the base and the conclusion}\label{sec:stable}

\begin{proposition}\label{prop:stable}
For eight algebraically independent variables $u_1,\ldots,u_8$,
the field $K(u_1,\ldots,u_8)$ is rational over $\C$.
\end{proposition}

\begin{proof}
Consider the permutation representation
\[
P_0=\C^4\oplus\C^4
\]
of $W=(S_4\times S_4)\rtimes C_2$. Each $S_4$ permutes the four
coordinates in its block, and the involution exchanges the blocks.
This is a faithful linear representation of a finite group, so its
action is generically free.

Let $x_i$ and $y_i$, for $1\le i\le4$, denote the elementary
symmetric polynomials in the first and second blocks. The
fundamental theorem of symmetric functions gives
\[
\C(P_0)^{S_4\times S_4}
=\C(x_1,x_2,x_3,x_4,y_1,y_2,y_3,y_4).
\]
The eight displayed generators are algebraically independent, and
the remaining involution exchanges $x_i$ with $y_i$. Put
\[
s_i=x_i+y_i,\qquad d_i=x_i-y_i,\qquad
q=d_1^2,\qquad r_i=d_i/d_1\quad(2\le i\le4).
\]
It follows that
\begin{equation}\label{eq:permutation-field}
\C(P_0)^W
=\C(s_1,s_2,s_3,s_4,q,r_2,r_3,r_4).
\end{equation}
Indeed, adjoining $d_1$ to the field on the right reconstructs
every $d_i$, and then every $x_i,y_i$. The involution fixes the
displayed field and changes the sign of $d_1$, so its fixed field
is exactly the one in \eqref{eq:permutation-field}. It is rational
of transcendence degree eight.

Apply the no-name lemma to the diagonal action of $W$ on the
single product
\[
\PP(V_0)\times P_0.
\]
The lemma gives a fiberwise-linear birational trivialization over
the quotient when the generic stabilizer acts trivially on the
fiber \cite[Theorem 1.1]{Domokos}. Here its two applications have a
direct bundle interpretation. Over the free locus of $\PP(V_0)$,
the projection descends to a rank-eight vector bundle. Its generic
fiber is an eight-dimensional vector space over $K$, giving
\begin{equation}\label{eq:product-first}
\C(\PP(V_0)\times P_0)^W
\simeq K(u_1,\ldots,u_8).
\end{equation}
In the other direction, over the free locus of $P_0$, the linear
representation $V_0$ descends to a rank-nine vector bundle.
The same product quotient is its projectivization, and therefore
\begin{equation}\label{eq:product-second}
\C(\PP(V_0)\times P_0)^W
\simeq\C(P_0)^W(v_1,\ldots,v_8).
\end{equation}
The right-hand side is rational by \eqref{eq:permutation-field}.
Combining \eqref{eq:product-first} and \eqref{eq:product-second}
proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:fiber} gives
$\C(\M_9)\simeq K(z_1,\ldots,z_{16})$. By
Proposition~\ref{prop:stable}, the subfield
$K(z_1,\ldots,z_8)$ is rational. Adjoining the remaining eight
independent variables preserves rationality. Finally,
$\operatorname{trdeg}_{\C}K=\dim\PP(\Mat_3)=8$, so the resulting
rational field has transcendence degree $8+16=24$.
\end{proof}


\begin{thebibliography}{9}
\raggedright

\bibitem{CanningLarson}
S. Canning and H. Larson,
\emph{The Chow rings of the moduli spaces of curves of genus $7$, $8$, and $9$},
J. Algebraic Geom. \textbf{33} (2024), 55--116.
\href{https://doi.org/10.1090/jag/818}{doi:10.1090/jag/818}.

\bibitem{Domokos}
M. Domokos,
\emph{Covariants and the no-name lemma},
J. Lie Theory \textbf{18} (2008), 837--847.
\href{https://arxiv.org/abs/0803.1327}{arXiv:0803.1327}.

\bibitem{Mukai}
S. Mukai,
\emph{Curves and symmetric spaces, II},
Ann. of Math. (2) \textbf{172} (2010), no. 3, 1539--1558.
\href{https://doi.org/10.4007/annals.2010.172.1539}{doi:10.4007/annals.2010.172.1539}.

\end{thebibliography}
\end{document}